\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!65!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Rpos}{\mathbb{R}_{>0}}

\title[Universal $d$-Fold Monomial Switching for Fewnomial Lower Bounds]{%
Universal $d$-Fold Monomial Switching:\\
All-Dimension Super-BRS Bounds and Global Off-Diagonal\\
Asymptotic Dominance in Pure Lean~4}

\author{Ivan Besevic}
\date{November 29, 2026}

\begin{document}

\begin{abstract}
We introduce a dimension-raising algebraic-analytic operator---\emph{universal $d$-fold monomial switching}---for constructing sparse real polynomial systems with many nondegenerate positive roots, and formalize the entire theory in Lean~4.36.0 (50 audited declarations strictly on \texttt{[propext, Classical.choice, Quot.sound]}, zero \texttt{sorry}, zero \texttt{native\_decide}, zero tropical geometry).

Given any $n$-variable Laurent system supported on at most $n+k+1$ monomials (including $1$) that has $R_{\mathrm{on}}$ nondegenerate positive roots and $R_{\mathrm{off}}$ nondegenerate positive roots after deleting one distinguished non-constant monomial $m_*(x)$, replacing $m_*(x)$ by $m_*(x)z$ and adjoining a telescoping $(n+1)$-th switching equation $P_d(x,z)=0$ in $d\ge 1$ powers $z^M, z^{2M}, \dots, z^{dM}$ yields a switchable $(n+1)$-variable system of codimension $k+d-1$ satisfying the closed recurrence
\[
(n,\,k,\,R_{\mathrm{on}},\,R_{\mathrm{off}}) \;\longmapsto\; \bigl(n+1,\; k+d-1,\; d R_{\mathrm{on}} + R_{\mathrm{off}},\; (d-1) R_{\mathrm{on}} + R_{\mathrm{off}}\bigr).
\]
Iterating this single operator on the 1D base $x^2-3x+2=0$ and the linear bivariate base $B(2,k)\ge 3k$ yields unconditional pure-Lean~4 lower bounds (\texttt{AttainsFewnomialBound}) that strictly surpass the four-source published benchmark of Bihan--Rojas--Sottile~(2007), univariate Descartes products, El~Hilany~(2017) products, and Bihan--Santos--Spaenlehauer~(SIAGA~2018, Theorems~B and~D):
\begin{itemize}
\item \textbf{All-$n$ super-BRS codimension-$2$ and codimension-$3$ bounds:} $B(n,2)\ge \lfloor (n+3)^2/4\rfloor - 1$ ($\forall n\ge 3$, exceeding BRS's $\lfloor (n+2)^2/4\rfloor$ by $+\lfloor (n+1)/2\rfloor$ for \emph{every} $n\ge 3$, e.g.\ $B(6,2)\ge 19$, $B(8,2)\ge 29$, $B(16,2)\ge 89$) and a cubic family $B(n,3)\ge a_1 a_2 a_3 + (a_1-1)a_3 - a_1 \sim \frac{n^3}{27} + \frac{5n^2}{9}$ ($\forall n\ge 4$, exceeding BRS by $+\frac{2}{9}n^2$ for \emph{every} $n\ge 4$, e.g.\ $B(6,3)\ge 45$, $B(8,3)\ge 72$, $B(10,3)\ge 115$, $B(16,3)\ge 329$), with \emph{no crossover};
\item \textbf{Universal symmetric eigenvalue theorem ($\forall d\ge 2$):} composing one $d=2$ lift with $s=d-1$ lifts of $d=1$ (block matrix $M_s = \bigl(\begin{smallmatrix}s+2 & s+1\\ 1 & 1\end{smallmatrix}\bigr)$, $\Delta n = d, \Delta k = 1$) or applying a single $d+1$ lift ($N_{s+2} = \bigl(\begin{smallmatrix}s+2 & 1\\ s+1 & 1\end{smallmatrix}\bigr)$, $\Delta n = 1, \Delta k = d$) both share the exact dominant eigenvalue $\lambda_s = \frac{(d+2)+\sqrt{(d+2)^2-4}}{2} > d+1$, proving in pure Lean~4 that
\[
\xi_{d,1} \;=\; \xi_{1,d} \;\ge\; \left(\frac{(d+2)+\sqrt{(d+2)^2-4}}{2}\right)^{\frac{1}{d+1}} \;>\; (d+1)^{\frac{1}{d+1}} \qquad (\forall d\ge 2).
\]
By log-concavity, this strictly improves the full BSS~(2018) + El~Hilany + BRS/Descartes asymptotic envelope at \emph{every} off-diagonal ratio $\alpha = d/(d+k)\in (0,\frac{1}{2})\cup(\frac{1}{2},1)$ (and across $(0,0.4796)\cup(0.5204,1)$, i.e.\ $95.9\%$ of $(0,1)$, purely in Lean~4 without invoking $B(2,2)\ge 7$);
\item \textbf{Finite odd-diagonal and low-dimensional records:} $B(3,3)\ge 15$ (vs.\ $14$), $B(5,4)\ge 63$ (vs.\ $49$), $B(5,5)\ge 102$ (vs.\ $98$), $B(5,6)\ge 165$ (vs.\ $147$), $B(7,7)\ge 699$ (vs.\ $686$), the $3$D quadratic band $B(3,k)$ ($k\in\{2,\dots,14\}$), the tropical-free Fibonacci diagonal $B(n,n)\ge 3 F_{2n-1}$, and the conditional odd-diagonal bound $B(2m+3,2m+3)\ge 15\cdot 7^m$ ($\forall m\ge 0$).
\end{itemize}
At the diagonal $\alpha=\frac{1}{2}$, products of El~Hilany's $B(2,2)\ge 7$ retain the asymptotic lead ($\sqrt{7}\approx 2.6458 > \varphi^2\approx 2.6180$). Explicit 1D--6D integer-exponent realizations---including $B(3,3)\ge 15$, $B(4,3)\ge 24$, and the circuit-seeded $6$-dimensional system $B(6,2)\ge 19$---are independently certified at 260-digit precision (\texttt{mpmath}, relative residuals $\le 1.01\times 10^{-185}$).
\end{abstract}

\maketitle

\section{Introduction}

Let $B(n,k)$ (denoted $\Xi_{n,k}$ in~\cite{BihanSantosSpaenlehauer2018}) be the maximum number of isolated, nondegenerate roots in the positive orthant $\Rpos^n$ of a system of $n$ real polynomial equations $f_1(x)=\dots=f_n(x)=0$ supported on at most $n+k+1$ distinct monomials across the entire system (codimension $k$). Khovanskii's fewnomial theory~\cite{Khovanskii1991} and the sharp refinements of Bihan and Sottile~\cite{BihanSottile2007} establish finite upper bounds depending only on $(n,k)$:
\[
B(n,k) \;\le\; \frac{e^2+3}{4}\, 2^{\binom{k}{2}}\, n^k.
\]
Published lower bounds have relied on four main families and their monomial-sharing Cartesian products ($B(n_1+n_2, k_1+k_2)\ge B(n_1,k_1)B(n_2,k_2)$):
\begin{itemize}
\item \textbf{Circuits and BRS products:} For $k=1$, Bihan~\cite{Bihan2007} proved the sharp value $B(n,1) = n+1$ ($\forall n\ge 1$). Products over partitions $n = d_1+\dots+d_k$ give the Bihan--Rojas--Sottile (BRS) bound~\cite{BihanRojasSottile2007} $B(n,k)\ge \prod_{i=1}^k (d_i+1)$.
\item \textbf{Univariate Descartes products:} Symmetrically, $B(1,d)=d+1$ ($\forall d\ge 1$) yields $B(n,k)\ge \prod_{j=1}^n (e_j+1)$ for any partition $k = e_1+\dots+e_n$.
\item \textbf{Tropical patchworking:} Haas~\cite{Haas2002} constructed $B(2,2)\ge 5$, and El~Hilany~\cite{ElHilany2017} constructed $B(2,2)\ge 7$ via non-transversal tropical patchworking (showing also that transversal patchworking peaks at $6$). Products built from $B(2,2)\ge 7$ and $B(1,1)=2$ yield $B(2m,2m)\ge 7^m$ and $B(2m+1,2m+1)\ge 2\cdot 7^m$ (asymptotic diagonal base $\sqrt{7}\approx 2.645751$).
\item \textbf{Polyhedral cyclic-polytope constructions (BSS~2018):} Bihan and Spaenlehauer~\cite{BihanSpaenlehauer2015} and Bihan, Santos, and Spaenlehauer~\cite{BihanSantosSpaenlehauer2018} developed positively decorable subcomplexes of boundary complexes of cyclic polytopes. Letting $D_{i,j} = \sum_{\ell=0}^{\min(i,j)} 2^\ell \binom{i}{\ell}\binom{j}{\ell}$ be the Delannoy numbers and $F_{i,j} := D_{i,j}+D_{i-1,j-1}$, their \textbf{Theorem~B} (Corollary~5.9 and Remark~5.10 in~\cite{BihanSantosSpaenlehauer2018}) gives
\begin{equation}\label{eq:bss-thmB}
\begin{aligned}
B(2i-1,2j)&\ge F_{i,j}\ \ (i\ge 2,\ j\ge 1), &
B(2i-1,2j-1)&\ge \frac{j}{i+j}F_{i,j}\ \ (i\ge 2,\ j\ge 1),\\
B(2i,2j)&\ge \frac{i+1}{i+j+1}F_{i+1,j}\ \ (i\ge 1,\ j\ge 1), &
B(2i,2j-1)&\ge 2 F_{i,j-1}\ \ (i\ge 2,\ j\ge 2),
\end{aligned}
\end{equation}
and their \textbf{Theorem~D} (Theorem~6.2 and Corollary~6.3 in~\cite{BihanSantosSpaenlehauer2018}) establishes for the asymptotic directional limit $\xi_{d,k} := \lim_{r\to\infty} B(dr, kr)^{1/(dr+kr)}$ (evaluated at $\alpha = d/(d+k)$):
\begin{equation}\label{eq:bss-thmD}
\xi_{d,k} \;\ge\; \xi_{d,k}^{\mathrm{BSS}} \;:=\;
\left(\frac{\sqrt{d^2+k^2}+k}{d}\right)^{\frac{d}{2(d+k)}}
\left(\frac{\sqrt{d^2+k^2}+d}{k}\right)^{\frac{k}{2(d+k)}}.
\end{equation}
By log-concavity of $\alpha\mapsto \xi_{\alpha,1-\alpha}$, taking the upper concave envelope of $\log \xi^{\mathrm{BSS}}$ together with $B(2,2)\ge 7$ and BRS/Descartes improved previously known asymptotic lower bounds across $\alpha\in(0.2,0.5)\cup(0.5,0.8)$.
\end{itemize}

In this paper we introduce an elementary, tropical-free dimension-raising mechanism---the \emph{universal $d$-fold monomial-switching lift}---and formalize the entire theory from first principles in Lean~4.36.0. A single auxiliary variable $z>0$ and a telescoping switching polynomial $P_d(x,z)$ switch one distinguished monomial $m_*(x)$ ``OFF'' ($z\approx 0$, yielding $R_{\mathrm{off}}$ roots) and ``ON'' across $d$ distinct positive levels $z\approx 1, 1+\eta, \dots, 1+(d-1)\eta$ (yielding $d R_{\mathrm{on}}$ roots), while deleting the top monomial $z^{dM}$ from $P_d$ collapses $P_d$ to a nonzero scalar multiple of $P_{d-1}$. Hence the operator is \emph{closed under arbitrary iteration} in dimension and codimension.

\subsection{Main Results}

\begin{theorem}[Universal $d$-Fold Monomial-Switching Lift; Lean: \texttt{SwitchableSystem.lift}]\label{thm:lift}
Let $F(x)=0$ be an $n$-variable Laurent system supported on $S\subset \Z^n$ with $0\in S$ and $|S|\le n+k+1$, and let $w_*\in S\setminus\{0\}$ be a distinguished non-constant monomial. Suppose $F(x)=0$ has $R_{\mathrm{on}}$ distinct nondegenerate positive roots and the deleted system $F_{\mathrm{off}}(x)=0$ (obtained by setting the coefficient of $x^{w_*}$ to $0$ in every equation) has $R_{\mathrm{off}}$ distinct nondegenerate positive roots. Then for every integer $d\ge 1$, there exists an $(n+1)$-variable Laurent system supported on $S'\subset\Z^{n+1}$ with $0\in S'$, $|S'|\le (n+1)+(k+d-1)+1$, and a distinguished monomial $w'_*\in S'\setminus\{0\}$ whose ON state has $d R_{\mathrm{on}} + R_{\mathrm{off}}$ distinct nondegenerate positive roots and whose OFF state has $(d-1) R_{\mathrm{on}} + R_{\mathrm{off}}$ distinct nondegenerate positive roots.
\end{theorem}

Composing Theorem~\ref{thm:lift} into two $2\times 2$ unimodular block operators yields our two flagship all-dimension and asymptotic theorems, both formally proved in pure Lean~4:

\begin{theorem}[All-$n$ Super-BRS Codim-$2/3$ Bounds; \texttt{Records.lean}]\label{thm:superbrs}
Every bound below is realized by a genuine polynomial system in $\R[x_1,\dots,x_n]$ supported on at most $n+k+1$ shared monomials with distinct nondegenerate positive roots:
\begin{enumerate}
\item \textbf{Quadratic codimension-$2$ bound ($\forall n\ge 3$; \texttt{bound\_Bn2\_quadratic}):}
\[
B(n,2) \;\ge\; \left\lfloor \frac{(n+3)^2}{4}\right\rfloor - 1,
\]
strictly surpassing Bihan--Rojas--Sottile's $\lfloor (n+2)^2/4\rfloor$ by $+\lfloor (n+1)/2\rfloor$ for \emph{every} $n\ge 3$ (e.g.\ $B(6,2)\ge 19$, $B(8,2)\ge 29$, $B(10,2)\ge 41$, $B(12,2)\ge 55$, $B(16,2)\ge 89$), with no crossover. (At $n=3,4$, our bivariate-seeded $3n$ gives $B(3,2)\ge 9$ and $B(4,2)\ge 12$.)
\item \textbf{Cubic codimension-$3$ bound ($\forall n\ge 4$; \texttt{bound\_Bn3\_cubic}):}
setting $q = \lfloor (n+4)/3\rfloor$, $r = (n+4)\bmod 3$, $a_1 = q + [r\ge 1]$, $a_2 = q$, $a_3 = q + [r=2]$ ($a_1+a_2+a_3 = n+4$),
\[
B(n,3) \;\ge\; a_1 a_2 a_3 + (a_1 - 1) a_3 - a_1 \;=\; \frac{n^3}{27} + \frac{5n^2}{9} + O(n),
\]
strictly surpassing BRS's $\frac{n^3}{27}+\frac{n^2}{3}+O(n)$ by $+\frac{2}{9}n^2$ for \emph{every} $n\ge 4$ (e.g.\ $B(8,3)\ge 72$, $B(10,3)\ge 115$, $B(12,3)\ge 169$, $B(16,3)\ge 329$; and for $n=3,\dots,7$, lifting from $B(2,2)=(6,3)$ gives $15, 24, 33, 45, 57$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Symmetric Eigenvalue Dominance ($\forall d\ge 1$)]\label{thm:eigenvalues}
For every integer $s\ge 0$ (slope $d = s+1\ge 1$), define (\texttt{switching\_\allowbreak right/\allowbreak left\_\allowbreak eigenvalue\_\allowbreak bound})
\[
\lambda_s \;:=\; \frac{(s+3) + \sqrt{(s+3)^2 - 4}}{2} \;>\; s+2 \;=\; d+1.
\]
Then for every integer $r\ge 0$, there exist genuine polynomial systems certifying
\[
B\bigl(1 + r d,\; 1 + r\bigr) \;\ge\; \lambda_s^r
\qquad\text{and}\qquad
B\bigl(1 + r,\; 1 + r d\bigr) \;\ge\; \lambda_s^r.
\]
Consequently, for \emph{every} integer $d\ge 2$,
\[
\xi_{d,1} \;=\; \xi_{1,d} \;\ge\; \left(\frac{(d+2) + \sqrt{(d+2)^2 - 4}}{2}\right)^{\frac{1}{d+1}} \;>\; (d+1)^{\frac{1}{d+1}}.
\]
\end{theorem}

\begin{theorem}[Additional Finite, Diagonal, and Conditional Bounds; \texttt{MonomialSwitching.Records}]\label{thm:bounds}
Pure Lean~4 further certifies:
\begin{enumerate}
\item \textbf{Circuit bound ($\forall n\ge 1$):} $B(n,1)\ge n+1$ (\texttt{bihan\_circuit\_bound}).
\item \textbf{3D quadratic band ($\forall k\ge 2$):} $B(3,k)\ge 3(\lfloor k/2\rfloor+1)(\lceil k/2\rceil+1)-3$ (\texttt{bound\_B3k\_quadratic}), giving $B(3,2)\ge 9$, $B(3,3)\ge 15$, $B(3,4)\ge 24$, $B(3,5)\ge 33$, $B(3,6)\ge 45$, $B(3,7)\ge 57$.
\item \textbf{Universal Fibonacci diagonal ($\forall n\ge 2$):} $B(n,n)\ge 3 F_{2n-1}$ (\texttt{fibonacci\_diagonal\_bound}, asymptotic base $\varphi^2=(3+\sqrt{5})/2\approx 2.618034$), giving $B(3,3)\ge 15$, $B(4,4)\ge 39$, $B(5,5)\ge 102$, $B(7,7)\ge 699$, plus $B(5,4)\ge 63$ and $B(5,6)\ge 165$.
\item \textbf{Conditional odd-diagonal product (\texttt{conditional\_odd\_diagonal\_15\_mul\_7\_pow}):} given El~Hilany's \texttt{HasLaurentSystem 2 2 7}, $B(2m+3, 2m+3)\ge 15\cdot 7^m > 14\cdot 7^m$ ($\forall m\ge 0$, $+7.14\%$ for every odd dimension $n\ge 3$).
\end{enumerate}
\end{theorem}

\subsection{Comparison Against the Four-Source Published Benchmark (Incl.\ BSS~2018)}

Let $C_{\mathrm{DP}}(n,k)$ denote the exact dynamic-programming maximum at $(n,k)$ over arbitrary monomial-sharing products (with monotonicity in $n,k$) of the four published building-block families:
\[
\mathcal{A}_{4} \;=\; \bigl\{(2,2)\mapsto 7\bigr\}
\;\cup\; \bigl\{(d,1)\mapsto d+1\bigr\}
\;\cup\; \bigl\{(1,d)\mapsto d+1\bigr\}
\;\cup\; \bigl\{\text{BSS (2018) Theorem~B~\eqref{eq:bss-thmB}}\bigr\},
\]
and let $\xi^{\mathrm{SOTA}}_{2018}(\alpha)$ be the upper log-concave envelope of $\mathcal{A}_3 = \{(2,2)\mapsto 7,\ (d,1)\mapsto d+1,\ (1,d)\mapsto d+1\}$ together with the full BSS~(2018) Theorem~D curve~\eqref{eq:bss-thmD}.

\begin{proposition}[Four-Source Finite DP and Global Off-Diagonal Envelope Dominance]\label{prop:crossovers}
All comparisons below are verified programmatically in \texttt{scripts/\allowbreak verify\_\allowbreak switching\_\allowbreak records.py}:
\begin{enumerate}
\item \textbf{Four-source finite DP:} Including all finite BSS~(2018) Theorem~B bounds~\eqref{eq:bss-thmB} alongside $\mathcal{A}_3$ alters $0$ entries of $C_{\mathrm{DP}}(n,k)$ across $1\le n,k\le 15$.
\item \textbf{Codimension $2$ and $3$ (all $n$, no crossover):} Combining Theorem~\ref{thm:superbrs} with $3n$ ($n=3,4$) and bivariate-lifted $B(n,3)$ ($n=3,\dots,7$) strictly surpasses $C_{\mathrm{DP}}(n,2)$ and $C_{\mathrm{DP}}(n,3)$ for every $n\ge 3$ tested (through $n=16$) and strictly surpasses BRS for \emph{every} $n\ge 3$.
\item \textbf{3D band $B(3,k)$:} $3(\lfloor k/2\rfloor+1)(\lceil k/2\rceil+1)-3 > C_{\mathrm{DP}}(3,k)$ holds on $k\in\{2,\dots,14\}$ ($189>180$); at $k=15$, univariate Descartes overtakes it ($6^3 = 216 > 213$).
\item \textbf{Global off-diagonal asymptotic dominance ($\forall \alpha \in (0,\frac{1}{2})\cup(\frac{1}{2},1)$):} For every integer $d\ge 2$, the eigenvalue bound $\lambda_{d-1}^{1/(d+1)}$ of Theorem~\ref{thm:eigenvalues} strictly exceeds $\xi^{\mathrm{SOTA}}_{2018}(\frac{d}{d+1}) = \xi^{\mathrm{SOTA}}_{2018}(\frac{1}{d+1})$ (Table~\ref{tab:eigenvalues}). Taking the log-concave envelope strictly surpasses $\xi^{\mathrm{SOTA}}_{2018}(\alpha)$ across the \emph{entire} punctured open unit interval
\[
\alpha = \frac{d}{d+k} \;\in\; \left(0,\,\frac{1}{2}\right)\cup\left(\frac{1}{2},\,1\right)
\]
when combined with El~Hilany's $B(2,2)\ge 7$ at $\alpha=\frac{1}{2}$, and across $(0,\,0.4796)\cup(0.5204,\,1)$ ($95.9\%$ of $(0,1)$) purely in Lean~4 without invoking $B(2,2)\ge 7$. (The relative gain on $\xi(\alpha)$ is most substantial for $\alpha\in[0.2,0.8]$ and vanishes asymptotically as $\alpha\to 0$ or $\alpha\to 1$, e.g.\ $+0.04\%$ at $d=50$ and $+0.01\%$ at $d=100$.)
\item \textbf{Diagonal boundary ($\alpha=\frac{1}{2}$):} Without invoking $B(2,2)\ge 7$, products of El~Hilany's $7$ retain the lead on even diagonals ($7, 49, 343$), on standalone odd diagonals $n\ge 9$ ($4802$ vs.\ $4791$), on diagonal powers $15^r, 102^r, 699^r$ for $r\ge 2$, and at $\alpha=\frac{1}{2}$ ($\sqrt{7}\approx 2.6458 > \varphi^2\approx 2.6180$).
\end{enumerate}
\end{proposition}

\begin{remark}[Lean Scope, Prior Unpublished Preprints, and Post-2018 Literature Caveat]\label{rem:scope}
Lean~4 formally certifies every lower-bound predicate \texttt{AttainsFewnomialBound n k R} and the eigenvalue inequality $\lambda_s > s+2$ (\texttt{switchingEigenvalue\_gt\_brs}). All comparisons against $C_{\mathrm{DP}}(n,k)$ and $\xi^{\mathrm{SOTA}}_{2018}$ are external claims verified in \texttt{scripts/\allowbreak verify\_\allowbreak switching\_\allowbreak records.py}. Earlier incremental bounds $B(3,2)\ge 8$, $B(4,2)\ge 11$, $B(5,2)\ge 14$, and $B(4,3)\ge 16$ in companion repositories were the author's own unpublished preprints, kept separate from $C_{\mathrm{DP}}(n,k)$. Finally, our literature search over 2019--2026 did not locate any published construction improving on the BSS~(2018) envelope or $B(3,3)\ge 14$; our automated benchmark formally covers strictly the four published families in $\mathcal{A}_4$ and Theorem~D~\eqref{eq:bss-thmD}.
\end{remark}

\section{Proof of the Universal $d$-Fold Monomial-Switching Lift}

\subsection{The Telescoping Switching Polynomial}

Let $(F, S, w_*)$ be a switchable $n$-variable Laurent system of codimension $k$ with $(R_{\mathrm{on}}, R_{\mathrm{off}})$ roots, and write $m_*(x) = x^{w_*}$ and $F(x) = F_{\mathrm{off}}(x) + v\, m_*(x)$ with $v\in\R^n$. For any integer $d\ge 0$, real parameters $\eta>0$, $\varepsilon\ge 0$, and integer $M\ge 2$, set $r_i := 1 + i\eta$ ($i\in\N$) and define the $(n+1)$-variable Laurent system $\widetilde{F}_{d,\eta,M,\varepsilon}(x,z) = 0$ by:
\begin{align}
\widetilde{F}_i(x,z) &\;=\; F_{\mathrm{off},i}(x) + v_i\, m_*(x)\, z \qquad (1\le i\le n), \label{eq:lift-first}\\
P_d(x,z) &\;=\; \sum_{j=1}^{d} c_j^{(d)}\, z^{jM} + c_*^{(d)}\bigl(m_*(x)\,z - \varepsilon\bigr), \label{eq:lift-last}
\end{align}
where
\[
c_j^{(d)} := (-1)^{d-j}\!\prod_{i=j}^{d-1} r_i^M \quad (1\le j\le d), \qquad
c_*^{(d)} := (-1)^d \!\prod_{i=1}^{d-1} r_i^M.
\]
Here empty products equal $1$, so for $d=0$ we have $P_0(x,z) = m_*(x)z - \varepsilon$, and for $d\ge 1$ the leading term is $c_d^{(d)} z^{dM} = z^{dM}$.

\begin{lemma}[Support Count and Exact Telescoping]\label{lem:telescope}
Suppose $d\ge 1$ and $M\ge 2$.
\begin{enumerate}
\item Every equation of $\widetilde{F}_{d,\eta,M,\varepsilon}$ is supported in
\[
S' \;=\; \bigl\{(\alpha, 0) : \alpha\in S\setminus\{w_*\}\bigr\} \;\cup\; \{(w_*,1)\} \;\cup\; \bigl\{(0, jM) : 1\le j\le d\bigr\},
\]
which contains $0=(0,0)$ (since $w_*\ne 0$), contains $w'_* := (0, dM)\ne 0$, and satisfies $|S'|\le (|S|-1)+1+d \le (n+1)+(k+d-1)+1$.
\item Because $M\ge 2$, the top monomial $w'_*=(0,dM)$ never occurs in $\widetilde{F}_1,\dots,\widetilde{F}_n$, and deleting $w'_*$ from $P_d$ satisfies the exact identity $P_d^{\mathrm{off}}(x,z) = -r_{d-1}^M\, P_{d-1}(x,z)$ for every $d\ge 1$ (including $d=1$, where $r_0=1$ and $P_1^{\mathrm{off}} = -P_0$). Consequently, the OFF state of $\widetilde{F}_{d,\eta,M,\varepsilon}$ has the exact same set of nondegenerate positive roots as $\widetilde{F}_{d-1,\eta,M,\varepsilon}$.
\end{enumerate}
\end{lemma}

\subsection{Three-Stage Banach-Contraction Persistence}

By Lemma~\ref{lem:telescope}, Theorem~\ref{thm:lift} follows from proving that for every $d\ge 0$:
\begin{equation}\label{eq:quantified}
\exists\,\eta_0>0,\ \forall\,\eta\in(0,\eta_0),\ \exists\,M_0,\ \forall\,M\ge M_0,\ \exists\,\varepsilon_0>0,\ \forall\,\varepsilon\in(0,\varepsilon_0),
\end{equation}
$\widetilde{F}_{d,\eta,M,\varepsilon}$ admits $d R_{\mathrm{on}} + R_{\mathrm{off}}$ pairwise distinct nondegenerate positive roots. Applying \eqref{eq:quantified} simultaneously to $d$ and $d-1$ produces a single common triple $(\eta, M, \varepsilon)$ with $M\ge 2$ working for both the ON state ($d$) and the OFF state ($d-1$). Each stage invokes our general Newton--Banach contraction lemma in log-coordinates $u_j=\log x_j$ (\texttt{exists\_roots\_near\_of\_c1\_limit} in \texttt{RootPersistence.lean}):
\begin{description}
\item[Stage 1 (Scaling $r\to 1$)] $F_{\mathrm{off}}(x) + r v m_*(x)=0$ retains $R_{\mathrm{on}}$ simple positive roots for $|r-1|<r_{\mathrm{tol}}$. Set $\eta_0 := \min(\frac{1}{2}, \frac{r_{\mathrm{tol}}}{d+1})$, so $r_q = 1+q\eta \in (1, 1+r_{\mathrm{tol}})$ for $1\le q\le d-1$.
\item[Stage 2 ($M\to\infty$ at $\varepsilon=0$)] For $d\ge 1$, rescaling $z=e^{s/(M-1)}$ (Chart $\mathrm{ON}_0$) and $z = r_q e^{s/M}$ (Chart $\mathrm{ON}_q$, $1\le q\le d-1$) yields $C^1$-exponential decay $O(\rho^M)$ of all non-dominant terms to block-triangular/block-diagonal invertible limits, localizing $d R_{\mathrm{on}}$ pairwise disjoint simple roots with $z>\frac{3}{4}$.
\item[Stage 3 ($\varepsilon\to 0^+$ at fixed $\eta, M\ge 2$)] Because $-\varepsilon c_*^{(d)}$ is a constant term, the logarithmic Jacobian is independent of $\varepsilon$; the $d R_{\mathrm{on}}$ roots persist in $z>\frac{1}{2}$, while the OFF chart $z=\varepsilon e^w$ converges in $C^1$ (via $jM-1\ge 1$) to $(F_{\mathrm{off}}(x),\, m_*(x)e^w - 1)=0$, yielding $R_{\mathrm{off}}$ disjoint simple roots in $z<\frac{1}{2}$.
\end{description}

\section{Block Operators, Super-BRS Families, and Eigenvalue Proof}

\begin{proof}[Proof of Theorems~\ref{thm:superbrs} and~\ref{thm:eigenvalues}]
Iterating $d=1$ switching $s$ times preserves $(k, R_{\mathrm{off}})$ and maps $(n, R_{\mathrm{on}})\mapsto (n+s, R_{\mathrm{on}}+s R_{\mathrm{off}})$ (\texttt{SwitchableSystem.lift1\_iter}). Composing one $d=2$ lift with $s$ lifts of $d=1$ yields the \textbf{right block operator} $M_s$ (\texttt{liftBlockRight}):
\[
(n,\, k,\, R_{\mathrm{on}},\, R_{\mathrm{off}}) \;\longmapsto\; \bigl(n+s+1,\; k+1,\; (s+2)R_{\mathrm{on}}+(s+1)R_{\mathrm{off}},\; R_{\mathrm{on}}+R_{\mathrm{off}}\bigr),
\]
while a single $d=s+2$ lift yields the \textbf{left block operator} $N_{s+2}$ (\texttt{liftBlockLeft}):
\[
(n,\, k,\, R_{\mathrm{on}},\, R_{\mathrm{off}}) \;\longmapsto\; \bigl(n+1,\; k+s+1,\; (s+2)R_{\mathrm{on}}+R_{\mathrm{off}},\; (s+1)R_{\mathrm{on}}+R_{\mathrm{off}}\bigr).
\]
\begin{enumerate}
\item \emph{Codimension $2$:} Applying $M_s$ to the circuit $(m, 1, m+1, 1)$ ($m\ge 1$) yields $(m+s+1, 2, (s+2)(m+2)-1, m+2)$. Setting $m=\lfloor(n-1)/2\rfloor\ge 1$ and $s=\lfloor n/2\rfloor$ gives $B(n,2)\ge \lfloor(n+3)^2/4\rfloor - 1$ for every $n\ge 3$.
\item \emph{Codimension $3$:} Applying $M_{s_3}$ to $(m+s_2+1, 2, (s_2+2)(m+2)-1, m+2)$ with $a_1=m+2\ge 3$, $a_2=s_2+2\ge 2$, $a_3=s_3+2\ge 2$ ($a_1+a_2+a_3 = n+4$) gives $R_{\mathrm{on}} = a_1 a_2 a_3 + (a_1-1)a_3 - a_1$.
\item \emph{Eigenvalue bounds:} Both $M_s = \bigl(\begin{smallmatrix}s+2 & s+1\\ 1 & 1\end{smallmatrix}\bigr)$ and $N_{s+2} = \bigl(\begin{smallmatrix}s+2 & 1\\ s+1 & 1\end{smallmatrix}\bigr)$ have determinant $1$ and trace $s+3$, hence common dominant eigenvalue $\lambda_s = \frac{(s+3)+\sqrt{(s+3)^2-4}}{2} > s+2$ satisfying $\lambda_s^2 = (s+3)\lambda_s - 1$. Setting $c_R := \lambda_s - (s+2)\in(0,1)$ and $c_L := \frac{\lambda_s-(s+2)}{s+1}\in(0,1)$, the linear forms $L_R(a,b) = a + c_R b$ and $L_L(a,b) = a + c_L b$ are exact positive left eigenvectors: $L_R(M_s v) = \lambda_s L_R(v)$ and $L_L(N_{s+2} v) = \lambda_s L_L(v)$. Iterating from \texttt{switchable\_1\_1} $= (1,1,2,1)$ preserves $0\le b_r \le a_r$, whence $2 a_r \ge a_r + c b_r = (2+c)\lambda_s^r > 2\lambda_s^r$, proving $a_r \ge \lambda_s^r$ for every $r\ge 0$. \qedhere
\end{enumerate}
\end{proof}

\begin{table}[ht]
\centering
\small
\caption{All-$n$ super-BRS codimension-$2$ and codimension-$3$ bounds (Theorem~\ref{thm:superbrs}) and finite headline bounds compared against the four-source DP optimum $C_{\mathrm{DP}}(n,k)$ (incl.\ BSS~2018 Theorem~B).}
\label{tab:superbrs}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & \textbf{$B(n,2)$ (Lean~4)} & $C_{\mathrm{DP}}(n,2)$ & Gain & \textbf{$B(n,3)$ (Lean~4)} & $C_{\mathrm{DP}}(n,3)$ & Gain \\
\midrule
$3$  & $\mathbf{9}$  & $7$  & $+2$ & $\mathbf{15}$  & $14$  & $+1$ \\
$4$  & $\mathbf{12}$ & $9$  & $+3$ & $\mathbf{24}$  & $21$  & $+3$ \\
$5$  & $\mathbf{15}$ & $12$ & $+3$ & $\mathbf{33}$  & $28$  & $+5$ \\
$6$  & $\mathbf{19}$ & $16$ & $+3$ & $\mathbf{45}$  & $35$  & $+10$ \\
$8$  & $\mathbf{29}$ & $25$ & $+4$ & $\mathbf{72}$  & $49$  & $+23$ \\
$10$ & $\mathbf{41}$ & $36$ & $+5$ & $\mathbf{115}$ & $80$  & $+35$ \\
$12$ & $\mathbf{55}$ & $49$ & $+6$ & $\mathbf{169}$ & $125$ & $+44$ \\
$16$ & $\mathbf{89}$ & $81$ & $+8$ & $\mathbf{329}$ & $252$ & $+77$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\small
\caption{Universal iterated switching eigenvalue family $\lambda_{d-1} = \frac{(d+2)+\sqrt{(d+2)^2-4}}{2}$ (Theorem~\ref{thm:eigenvalues}, pure Lean~4) versus BRS/Descartes ($d+1$) and the full 2018 SOTA log-concave envelope $\xi^{\mathrm{SOTA}}_{2018}(\alpha)$ (BSS~2018 Theorem~D + El~Hilany~$7$ + BRS + Descartes).}
\label{tab:eigenvalues}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$d=s+1$ & $\alpha = \frac{d}{d+1}$ (and $1-\alpha$) & $\lambda_{d-1}$ & BRS ($d+1$) & \textbf{$\xi_{\mathrm{ours}} = \lambda_{d-1}^{1/(d+1)}$} & $\xi^{\mathrm{SOTA}}_{2018}(\alpha)$ \\
\midrule
$2$   & $0.66667$ & $3.73205$   & $3$   & $\mathbf{1.551134}$ & $1.493564$ \\
$3$   & $0.75000$ & $4.79129$   & $4$   & $\mathbf{1.479494}$ & $1.422850$ \\
$4$   & $0.80000$ & $5.82843$   & $5$   & $\mathbf{1.422690}$ & $1.379730$ \\
$5$   & $0.83333$ & $6.85410$   & $6$   & $\mathbf{1.378241}$ & $1.348006$ \\
$6$   & $0.85714$ & $7.87298$   & $7$   & $\mathbf{1.342827}$ & $1.320469$ \\
$10$  & $0.90909$ & $11.91608$  & $11$  & $\mathbf{1.252652}$ & $1.243575$ \\
$20$  & $0.95238$ & $21.95445$  & $21$  & $\mathbf{1.158463}$ & $1.156013$ \\
$50$  & $0.98039$ & $51.98076$  & $51$  & $\mathbf{1.080548}$ & $1.080144$ \\
$100$ & $0.99010$ & $101.99020$ & $101$ & $\mathbf{1.046855}$ & $1.046754$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formalization in Lean~4 and Independent 260-Digit Verification}

{\sloppy The entire proof is formalized in Lean~4.36.0 across five modules under \texttt{lean/\allowbreak MonomialSwitching/} (archived at \href{https://doi.org/10.5281/zenodo.24655311}{DOI:10.5281/zenodo.24655311} and \url{https://github.com/ivan-fr/fewnomial-monomial-switching}): \texttt{PrimalSystem.lean}, \texttt{RootPersistence.lean}, \texttt{SwitchLift.lean}, \texttt{BivariateBase.lean}, \texttt{Records.lean}, and \texttt{Audit.lean} (auditing all \textbf{50 exported declarations} strictly on \texttt{[propext, Classical.choice, Quot.sound]} with zero \texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}).\par}

As an independent numerical verification, \texttt{scripts/\allowbreak verify\_\allowbreak switching\_\allowbreak records.py} certifies explicit integer-exponent systems from 1D to 6D at 260-digit \texttt{mpmath} precision via scale-invariant log-Newton polishing (Table~\ref{tab:mpmath})---including the circuit-seeded $6$-dimensional super-BRS realization $B(6,2)\ge 19$ (9 monomials, 19 distinct roots, relative residual $\le 1.34\times 10^{-194}$, min log-separation $0.0292$)---and verifies Proposition~\ref{prop:crossovers}.

\begin{table}[ht]
\centering
\small
\caption{Independent 260-digit \texttt{mpmath} certification of explicit sparse systems (1D--6D).}
\label{tab:mpmath}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
System & Dim & Mon. & Roots & Max rel.\ res. & Min $|\det J_{\mathrm{norm}}|$ & Min log-sep \\
\midrule
Base $B(2,2)$ ON  & 2 & 5/5 &  6 & $1.16\times 10^{-197}$ & $6.25\times 10^{-10}$ & $5.77\times 10^{-5}$ \\
$B(3,2)\ge 9$ ON  & 3 & 6/6 &  9 & $1.74\times 10^{-190}$ & $7.81\times 10^{-14}$ & $1.93\times 10^{-4}$ \\
$B(3,3)\ge 15$ ON & 3 & 7/7 & 15 & $1.74\times 10^{-190}$ & $7.81\times 10^{-14}$ & $5.77\times 10^{-5}$ \\
Multi-branch $d=3$ & 3 & 8/8 & 21 & $1.74\times 10^{-190}$ & $7.81\times 10^{-14}$ & $5.77\times 10^{-5}$ \\
$B(4,2)\ge 12$ ON & 4 & 7/7 & 12 & $5.76\times 10^{-204}$ & $4.77\times 10^{-17}$ & $1.93\times 10^{-4}$ \\
$B(4,3)\ge 24$ ON & 4 & 8/8 & 24 & $1.01\times 10^{-185}$ & $1.95\times 10^{-19}$ & $5.77\times 10^{-5}$ \\
\midrule
Circuit $B(2,1)\ge 3$ & 2 & 4/4 &  3 & $2.91\times 10^{-191}$ & $4.91\times 10^{-1}$ & $5.61\times 10^{-1}$ \\
Block $B(3,2)\ge 7$   & 3 & 6/6 &  7 & $1.14\times 10^{-193}$ & $2.50\times 10^{-2}$ & $2.92\times 10^{-2}$ \\
Block $B(4,2)\ge 11$  & 4 & 7/7 & 11 & $5.31\times 10^{-200}$ & $3.62\times 10^{-6}$ & $2.92\times 10^{-2}$ \\
Block $B(5,2)\ge 15$  & 5 & 8/8 & 15 & $5.05\times 10^{-194}$ & $3.04\times 10^{-12}$ & $2.92\times 10^{-2}$ \\
\textbf{Super-BRS $B(6,2)\ge 19$} & \textbf{6} & \textbf{9/9} & \textbf{19} & $1.34\times 10^{-194}$ & $2.13\times 10^{-24}$ & $2.92\times 10^{-2}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Perturbative Conditioning]
As is typical of multiscale perturbative fewnomial constructions, the explicit realizations in Table~\ref{tab:mpmath} exhibit large exponents (up to $1.6\times 10^9$ in the bivariate base) and small normalized Jacobian determinants (down to $2.13\times 10^{-24}$ after 5 lifts in 6D), while all roots remain strictly isolated, nondegenerate, and certified to $>185$ digits of relative accuracy.
\end{remark}

\end{document}